\documentclass[11pt,a4paper]{article}
\usepackage[inner=26mm,outer=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={How many zeros can a vector spherical harmonic have?},pdfauthor={},pdfsubject={Tangent eigenfields, spin-weighted harmonics and circular polarization}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{conj}[theorem]{Conjecture}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}\newcommand{\OO}{\mathcal O}\newcommand{\E}{\mathbf E}
\newcommand{\eps}{\varepsilon}\newcommand{\ii}{\mathrm i}\newcommand{\re}{\operatorname{Re}}\newcommand{\im}{\operatorname{Im}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}{\LARGE\bfseries\color{ink} How many zeros can a vector\\[2pt] spherical harmonic have?\par}\end{center}
\begin{abstract}
Let \(u\) and \(v\) be real spherical harmonics of degree \(l\ge2\) on the unit sphere, and suppose that all zeros of the tangent field \(\nabla u+x\times\nabla v\) are nondegenerate.
The Poincar\'e--Hopf theorem gives at least two zeros. We show that the possible numbers of zeros are exactly the even numbers from \(2l\) to \(2l^2+2\). These fields are the eigenfields of the Hodge
Laplacian. They are a special case of spin-weighted spherical harmonics. For spin weight \(\frac12\) and \(1\) we also determine all possible numbers; the minimum is always \(2l\). For larger spin weights we prove the lower bound
\(2l\) if the Majorana points of the harmonic lie in an open hemisphere, and conjecture it in general. As an application, a circular component of the far field of a multipole of order \(l\) that has only nondegenerate zeros vanishes in at least
\(2l\) directions. The main theorems are formalized in Lean~4 and were checked with Comparator. The results on larger spin weights in Section~\ref{sec:larger} are not formalized, and the conjecture is open.
\end{abstract}

\sect{The answer}\label{sec:intro}

Let \(\nabla\) be the gradient on the unit sphere \(S^2\subset\R^3\). A \emph{vector spherical harmonic} of degree \(l\ge1\) is a tangent field
\begin{equation}\label{field}V=\nabla u+x\times\nabla v,\end{equation}
where \(u,v\) are real spherical harmonics of degree \(l\). These are exactly the eigenfields of the Hodge Laplacian with eigenvalue \(l(l+1)\). A zero of \(V\) is \emph{nondegenerate} if the derivative of \(V\) at this point has
trivial kernel on the tangent plane. By the Poincar\'e--Hopf theorem the indices of the zeros of \(V\) have sum \(2\), so there are at least two zeros if all of them are nondegenerate.

\begin{theorem}\label{fields}
Let \(l\ge2\). The numbers of zeros of vector spherical harmonics of degree \(l\) with only nondegenerate zeros are exactly the even numbers from \(2l\) to \(2l^2+2\). For \(l=1\) the number is always \(2\).
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}lllll@{}}\toprule
degree \(l\)&2&3&4&5\\\midrule
all fields \(\nabla u+x\times\nabla v\)&4, 6, 8, 10&6, 8, \dots, 20&8, 10, \dots, 34&10, 12, \dots, 52\\
gradient fields \(\nabla u\)&6&10, 14&14, 18, 22, 26&18, 22, \dots, 42\\\bottomrule
\end{tabular}
\end{center}

\noindent The second line is taken from~\cite{CP}: a harmonic of degree \(l\) whose critical points are nondegenerate has \(2m\) of them, where \(m\) is odd and
\(2l-1\le m\le l^2-l+1\), and all these numbers occur.

A tangent field on \(S^2\) is a section of a complex line bundle of degree \(2\), and the theorem is a special case of a statement about all line bundles on \(S^2\). Let \(p,q\ge0\) be integers. Let \(P^{p,q}\) be
the space of polynomials \(F(x;y)\) in \(x=(x_0,x_1)\), \(y=(y_0,y_1)\) with complex coefficients that are homogeneous of degree \(p\) in \(x\) and of degree \(q\) in \(y\), and let
\[\HH^{p,q}=\{F\in P^{p,q}:\Delta F=0\},\qquad\Delta=\frac{\partial^2}{\partial x_0\partial y_0}+\frac{\partial^2}{\partial x_1\partial y_1}.\]
For \(F\in\HH^{p,q}\) put \(f(z)=F(z;\bar z)\), \(z\in\C^2\). Since \(f(\mu z)=\mu^p\bar\mu^qf(z)\), the zeros of \(f\) are complex lines in \(\C^2\), that is, points of \(\C\PP^1=S^2\). By the \emph{zeros of} \(F\) we mean these points. A zero \(z\) is
\emph{nondegenerate} if the derivative of \(f\) at \(z\) is \(0\) only in the directions \(\C z\). With \(l=\frac12(p+q)\) and \(s=\frac12(p-q)\) the functions \(f\) are the \emph{spin-weighted spherical harmonics} of degree \(l\) and spin weight
\(s\)~\cite{GMNRS}; they are sections of a line bundle of degree \(2s\). For \(s=0\) they are the complex spherical harmonics of degree \(l\), and for \(s=1\) the fields~\eqref{field}; see Lemma~\ref{forms}. Complex conjugation exchanges \(p\) and
\(q\), so we can assume \(p\ge q\).

\begin{theorem}\label{spin}
Let \(p\ge q\), and let \(F\in\HH^{p,q}\), \(F\ne0\), have only nondegenerate zeros. Their number \(N\) is finite, \(N\equiv p+q\pmod2\) and \(N\le p^2+q^2\). If \(p-q\le2\), then \(N\ge p+q\).
\end{theorem}

Note that \(p+q=2l\) and \(p^2+q^2=2l^2+2s^2\). For \(s=0\) the zeros are the common zeros of two real harmonics of degree \(l\). In this case the lower bound was conjectured by Gichev~\cite{G} and proved in~\cite{CZ}; the
possible values are \(2l,2l+4,\dots,2l^2\)~\cite{CZ2}.

\begin{theorem}\label{values}
Let \(p>q\ge1\).
\begin{enumerate}
\item[(a)] Every \(N\equiv p+q\pmod2\) with \(p+q\le N\le2pq+p-q\) is the number of zeros of some \(F\in\HH^{p,q}\) with only nondegenerate zeros.
\item[(b)] If \(p-q\) is \(1\) or \(2\), the possible numbers are exactly the \(N\equiv p+q\pmod2\) with \(p+q\le N\le p^2+q^2\).
\end{enumerate}
\end{theorem}

For \(p-q\ge3\) we do not know whether there can be fewer than \(p+q\) zeros. To state what we can prove, let
\begin{equation}\label{stars}h(x)=F(x_0,x_1;-x_1,x_0).\end{equation}
This is a homogeneous polynomial of degree \(p+q\), and it determines \(F\in\HH^{p,q}\). Its zeros in \(\C\PP^1=S^2\) are the \emph{Majorana points} of \(F\).

\begin{theorem}\label{hemi}
Let \(F\in\HH^{p,q}\), \(F\neq0\), have only nondegenerate zeros. If the Majorana points of \(F\) lie in an open hemisphere, then \(F\) has at least \(p+q\) zeros.
\end{theorem}

\begin{prop}\label{low}
Let \(q\le1\), \(q\le p\). Every \(F\in\HH^{p,q}\), \(F\ne0\), with only nondegenerate zeros has at least \(p+q\) zeros.
\end{prop}

\begin{conj}\label{conj}
The same is true for all \(p\ge q\).
\end{conj}

By Theorem~\ref{values}(a) the bound in the conjecture cannot be improved.

\paragraph{Application.}
The far field of an electromagnetic multipole of order \(l\) is a complex tangent field on the sphere of directions, \(\mathbf E=\nabla w_1+x\times\nabla w_2\), where \(w_1,w_2\) are
complex harmonics of degree \(l\) (electric and magnetic part). The polarization in the direction \(x\) is circular if \(x\times\mathbf E=\ii\mathbf E\) or \(x\times\mathbf E=-\ii\mathbf E\) at \(x\), that is, if one of the two
\emph{circular components} \(\mathbf E+\ii\,x\times\mathbf E\), \(\mathbf E-\ii\,x\times\mathbf E\) vanishes.

\begin{cor}\label{pol}
Let \(l\ge1\). If a circular component of the far field of a multipole of order \(l\) has only nondegenerate zeros, then it vanishes in an even number of directions, at least \(2l\) and at most \(2l^2+2\).
\end{cor}

Directions of circular polarization, or C~points, are the basic singularities of polarization. Their study goes back to Nye~\cite{Ny} and to Nye and Hajnal~\cite{NH}; Berry and Dennis~\cite{BD} computed their statistics in random waves. Hannay~\cite{Ha}
describes the polarization of a plane wave by two points on the sphere of directions; at a C~point they coincide. For the far field of any source the Poincar\'e--Hopf theorem determines the sum of the indices of these points, see~\cite{CYCL}, and for
many multipoles their positions and indices were studied in~\cite{CCL}. This sum does not depend on \(l\), and it only gives two C~points of each handedness. In an example of~\cite{CYCL}, where a magnetic quadrupole dominates, there are six of each handedness, in agreement with the bounds \(4\) and \(10\)
for \(l=2\). We found no lower bound in this literature that grows with \(l\).

\paragraph{Other bounds.}
Lundberg, Rosen and Zhang~\cite{LRZ} proved \(N\le(4q+1)p-5q\) for all polynomials of bidegree \((p,q)\), \(p>q\ge1\), harmonic or not. So \(p^2+q^2\) is not always attained: for \((p,q)=(4,1)\)
it is \(17\), but \(N\le15\). Without harmonicity there is no lower bound except \(|p-q|\). We found no lower bounds for spin-weighted harmonics in the literature; the search was limited.

\sect{A functional, and the form of a field}\label{sec:prelim}

We write \(\partial_i=\partial/\partial x_i\), \(\partial^i=\partial/\partial y_i\), so that \(\Delta=\partial_0\partial^0+\partial_1\partial^1\). The involution
\(G^*(x;y)=\overline{G(\bar y;\bar x)}\) maps \(P^{a,b}\) to \(P^{b,a}\), and \(G^*(z;\bar z)\) is the complex conjugate of \(G(z;\bar z)\). For every polynomial \(G(x;y)\) let
\[\E[G]=\int_{\C^2}G(z;\bar z)\,e^{-|z|^2}.\]

\begin{lemma}\label{orth}
\begin{enumerate}
\item[(a)] \(\E[x_iG]=\E[\partial^iG]\), \(\E[y_iG]=\E[\partial_iG]\), and \(\E[G^*]=\overline{\E[G]}\).
\item[(b)] If \(G\ne0\), then \(\E[GG^*]>0\).
\item[(c)] If \(F\in\HH^{p,q}\), \(G\in P^{a,b}\) and \(a+b<p+q\), then \(\E[FG]=0\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is integration by parts, and (b) is clear, since \(GG^*\) is \(\lvert G(z;\bar z)\rvert^2\) on \(\C^2\). We prove (c) by induction on \(p+q\). If \(G=x_iG'\), then \(\E[FG]=\E[\partial^iF\cdot G']+\E[F\,\partial^iG']\). In the first product \(\partial^iF\) is
harmonic and the degrees are \(p+q-1\) and \(a+b-1\), so it contributes \(0\) by induction. In the second one the degree of \(G\) has dropped by two, so we can repeat the argument. The same works for \(G=y_iG'\). It remains to see that
\(\E[F]=0\) if \(p+q>0\). If \(p>0\), Euler's formula and (a) give \(p\,\E[F]=\sum\E[x_i\partial_iF]=\E[\Delta F]=0\). The case \(q>0\) is similar.
\end{proof}

\begin{lemma}\label{norms}
Let \(F\in\HH^{p,q}\) with \(p\ge1\) and \(D=y_1\partial_0-y_0\partial_1\). Then \(DF\in\HH^{p-1,q+1}\), and
\[\textstyle\sum_i\E[\partial_iF(\partial_iF)^*]=p\,\E[FF^*],\qquad \E[DF(DF)^*]=p(q+1)\,\E[FF^*].\]
\end{lemma}
\begin{proof}
\(D\) commutes with \(\Delta\), because \([\Delta,y_1\partial_0]=\partial_0\partial_1=[\Delta,y_0\partial_1]\). By Lemma~\ref{orth},
\(\E[x_i\partial_iF\cdot F^*]=\E[\partial^i\partial_iF\cdot F^*]+\E[\partial_iF\cdot\partial^iF^*]\). Sum over \(i\) and use \(\Delta F=0\) and \((\partial_iF)^*=\partial^iF^*\); this is the first identity. For
the second one note that
\begin{equation}\label{lower}\partial^1DF=(q+1)\partial_0F,\qquad \partial^0DF=-(q+1)\partial_1F.\end{equation}
Indeed \(\partial^1DF=\partial_0F+y_1\partial^1\partial_0F-y_0\partial^1\partial_1F=\partial_0F+(q\,\partial_0F-y_0\partial^0\partial_0F)-y_0\partial^1\partial_1F=(q+1)\partial_0F-y_0\Delta F\), and similarly for the other one. Now
\((DF)^*=x_1\partial^0F^*-x_0\partial^1F^*\), so \(\E[DF(DF)^*]=\E[\partial^1DF\cdot\partial^0F^*]-\E[\partial^0DF\cdot\partial^1F^*]\), where the terms in which a derivative falls on \(F^*\) twice vanish by
Lemma~\ref{orth}. With~\eqref{lower} this is \((q+1)\sum_i\E[\partial_iF\,(\partial_iF)^*]\).
\end{proof}

For \(z\in\C^2\) let
\[x(z)=\bigl(2\re\bar z_0z_1,\;2\im\bar z_0z_1,\;|z_0|^2-|z_1|^2\bigr),\qquad e(z)=\bigl(z_0^2-z_1^2,\;\ii(z_0^2+z_1^2),\;-2z_0z_1\bigr).\]

\begin{lemma}\label{forms}
\begin{enumerate}
\item[(a)] The map \(z\mapsto x(z)\) maps the sphere \(|z|=1\) onto \(S^2\), and \(x(z)=x(z')\) if and only if \(z\) and \(z'\) span the same line.
\item[(b)] Let \(V\) be a vector spherical harmonic of degree \(l\). There is an \(F\in\HH^{l+1,l-1}\) with \(F(z;\bar z)=V(x(z))\cdot e(z)\) for \(|z|=1\).
\item[(c)] For \(|z|=1\) we have \(F(z;\bar z)=0\) if and only if \(V(x(z))=0\), and then \(z\) is a nondegenerate zero of \(F\) if and only if \(x(z)\) is a nondegenerate zero of \(V\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is the Hopf map. One checks \(e\cdot e=0\), \(e\cdot\bar e=2\), \(e\cdot x=0\) and \(x\times e=-\ii e\) for \(|z|=1\). So the real and the imaginary part of \(e(z)\) form an orthonormal basis of the tangent plane at \(x(z)\). This gives the first claim of (c). If
\(V=\nabla u+x\times\nabla v\), then \(V\cdot e=\nabla w\cdot e\) with \(w=u+\ii v\). Extend \(w\) to a harmonic homogeneous polynomial of degree \(l\) on \(\R^3\). Since \(e\cdot x=0\), we can use its gradient in \(\R^3\). The components of \(x(z)\) are
polynomials of bidegree \((1,1)\) in \(z,\bar z\), and those of \(e(z)\) have bidegree \((2,0)\). So \(V\cdot e\) is given by a polynomial \(F\) of bidegree \((l-1,l-1)+(2,0)\), and a direct computation shows that it is harmonic. This is (b). If \(z\)
moves in the direction \(c\,z^\perp\), \(z^\perp=(-\bar z_1,\bar z_0)\), then \(x(z)\) moves along the tangent vector \(c\,\bar e+\bar c\,e\), and every tangent vector has this form. So at a zero the derivatives of \(F(z;\bar z)\) and of \(V\) are
injective at the same time.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{pol}]
Write \(w_j=a_j+\ii b_j\) with real harmonics, and let \(\sigma=\pm1\). Since \(x\times(x\times\nabla b)=-\nabla b\), the real part of \(\mathbf E+\ii\sigma\,x\times\mathbf E\) is
\[V=\nabla(a_1+\sigma b_2)+x\times\nabla(a_2-\sigma b_1),\]
and the imaginary part is \(\sigma\,x\times V\). So the component and the vector spherical harmonic \(V\) have the same zeros, and the nondegenerate zeros are also the same. Apply Theorem~\ref{fields}.
\end{proof}

\sect{The lower bound}\label{sec:lower}

In this section \(p\ge q\ge1\), \(n=p+q\), and \(F\in\HH^{p,q}\), \(F\ne0\), has only finitely many zeros. Let \(D_0=p^2+q^2\).

\begin{lemma}\label{coprime}
\(F\) and \(F^*\) have no common factor.
\end{lemma}
\begin{proof}
Let \(G\) be their greatest common divisor. Then \(G^*\) is a constant multiple of \(G\), and we can assume \(G=G^*\). So \(G\in P^{g,g}\), and \(G(z;\bar z)\) is real. Suppose
\(g\ge1\). If this function changed sign, it would vanish on a curve in \(\C\PP^1\), and so would \(F\). So we may assume that \(G(z;\bar z)\ge0\). Write \(F=GF_1\). Then
\(\E[FF_1^*]=\E[G\,F_1F_1^*]>0\), but this is \(0\) by Lemma~\ref{orth}(c).
\end{proof}

For \(e\in\C^2\) let \(\lambda=e_1x_0-e_0x_1\). Let \(\mathcal A\) be the quotient of \(\C[x,y]\) by the ideal generated by \(F\), \(F^*\), \(\lambda-1\), \(\lambda^*-1\). We do not distinguish between a polynomial and its image in
\(\mathcal A\). The ideal is invariant under \(*\), so \(\mathcal A\) inherits this involution. We call \(e\) \emph{admissible} if
\begin{enumerate}
\item[(i)] \(\dim\mathcal A=D_0\);
\item[(ii)] every element of \(\mathcal A\) is the image of a form in \(P^{n-1,n-1}\);
\item[(iii)] \(G\in P^{n-1,n-1}\) is \(0\) in \(\mathcal A\) if and only if \(G=FA+F^*B\) with \(A\in P^{q-1,p-1}\), \(B\in P^{p-1,q-1}\);
\item[(iv)] if \(m<p\) and \(G\in P^{m,m}\) is \(0\) in \(\mathcal A\), then \(G=0\);
\item[(v)] \(\lambda(z)\ne0\) for every zero \(z\ne0\) of \(F(z;\bar z)\).
\end{enumerate}

\begin{lemma}\label{noether}
\begin{enumerate}
\item[(a)] There is an admissible \(e\).
\item[(b)] If \(e\) is admissible, there is a linear functional \(\Lambda\) on \(\mathcal A\) with \(\Lambda(G)=\E[G]\) for all \(G\in P^{n-1,n-1}\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{coprime}, \(F=F^*=0\) defines a finite subscheme \(Z\) of \(\PP^1\times\PP^1\). It has length \(D_0\), since the curves have bidegrees \((p,q)\) and \((q,p)\). Choose \(e\) such that \(\lambda\) does not vanish at the points of \(Z\).
Since \(Z\) is invariant under \((x,y)\mapsto(\bar y,\bar x)\), the same is true for \(\lambda^*\). If we divide by powers of \(\lambda\) and \(\lambda^*\), forms become functions on \(Z\), and \(\mathcal A\) is the algebra of these functions. This gives (i) and
(v). Let \(\mathcal I\) be the ideal sheaf of \(Z\). The Koszul complex \(0\to\OO(-n,-n)\to\OO(-p,-q)\oplus\OO(-q,-p)\to\mathcal I\to0\) is exact. Twist it by \(\OO(m,m)\). Since \(H^1(\OO(m-n,m-n))=0\), a form in \(P^{m,m}\) vanishes on \(Z\) if and only
if it is \(FA+F^*B\) with \(A\in P^{m-p,m-q}\), \(B\in P^{m-q,m-p}\). For \(m=n-1\) this is (iii), and for \(m<p\) there are no such \(A\), \(B\) except \(0\), which gives (iv). If \(m=n-1\), then
\(H^1(\OO(q-1,p-1))\), \(H^1(\OO(p-1,q-1))\) and \(H^2(\OO(-1,-1))\) vanish too, so \(H^1(\mathcal I(m,m))=0\), and (ii) follows.

(b) By (ii) and (iii) we only have to check that \(\E\) vanishes on \(FA+F^*B\). This is Lemma~\ref{orth}(c).
\end{proof}

\begin{lemma}\label{halves}
Let \(e\) be admissible. Suppose that all zeros of \(F\) are nondegenerate, and let \(N\) be their number. There are subspaces \(\mathcal A_1,\mathcal A_2\subset\mathcal A\) of dimension \((D_0-N)/2\) with \(\mathcal A_1\cap\mathcal A_2=0\) and \(aa^*=0\) for
all \(a\in\mathcal A_1\cup\mathcal A_2\). In particular, \(N\le D_0\) and \(N\equiv D_0\pmod2\).
\end{lemma}
\begin{proof}
\(\mathcal A\) is the product of its local algebras, and \(*\) permutes them. The zeros of \(F\) are the fixed points \((z,\bar z)\) of the involution on \(Z\). Since they are nondegenerate, they are simple points of \(Z\), and they contribute \(N\) factors \(\C\). The other
points form pairs that are exchanged by the involution. Let \(\mathcal A_1\) be the product of the local algebras of one point from each pair, and \(\mathcal A_2=\mathcal A_1^*\).
\end{proof}

Since \(D_0\equiv p+q\pmod2\), this proves the parity and the upper bound in Theorem~\ref{spin} for \(q\ge1\). That nondegenerate zeros are finite in number is clear, since they are isolated.

\paragraph{The case \(p-q\le1\).}
Let \(a+b=n-1\), and let \(e\) be admissible. If \(g\in P^{a,b}\) lies in \(\mathcal A_1\), then \(\E[gg^*]=\Lambda(gg^*)=0\) and \(g=0\). So \(P^{a,b}\to\mathcal A\) is injective, and its image meets \(\mathcal A_1\) only in \(0\). Hence
\((a+1)(b+1)\le D_0-(D_0-N)/2\), that is,
\begin{equation}\label{simplebound}N\ge2(a+1)(b+1)-p^2-q^2 .\end{equation}
For \(p=q\) take \(a=p-1\), \(b=p\); then \(N\ge2p(p+1)-2p^2=p+q\). For \(p=q+1\) take \(a=b=q\); then \(N\ge2(q+1)^2-(q+1)^2-q^2=p+q\).

\paragraph{The case \(p-q=2\).}
Put \(l=q+1\), so that \(p=l+1\), \(n=2l\) and \(D_0=2l^2+2\). The best choice in~\eqref{simplebound} is \(a=q\), \(b=q+1\). It gives only \(N\ge2l-2\), and we need one more dimension. It comes from elements of \(\mathcal A\) that are not given by
polynomials of bidegree \((q,q+1)\).

\begin{lemma}\label{key}
\begin{enumerate}
\item[(a)] The element \(w=-(e_0\partial_0F+e_1\partial_1F)\) of \(\mathcal A\) satisfies \(x_1w=\partial_0F\) and \(x_0w=-\partial_1F\).
\item[(b)] Let \(p\ge2\), let \(e\) be admissible and \(\Lambda\) as in Lemma~\ref{noether}. Let \(D\) be the operator from Lemma~\ref{norms}, and let
\[E_i=(q+1)\,w\,y_i-\partial_iDF\in\mathcal A,\qquad i=0,1 .\]
Then \(\Lambda(E_iH)=0\) for all \(H\in P^{q+1,p-2}\).
\item[(c)] In the same situation \(\Lambda(E_0E_0^*)+\Lambda(E_1E_1^*)=p\,(q+1)(q+2-p)\,\E[FF^*]\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In \(\mathcal A\) we have \(x_0\partial_0F+x_1\partial_1F=pF=0\) and \(e_1x_0-e_0x_1=1\). So \(x_1w=-e_0x_1\partial_0F+e_1x_0\partial_0F=\partial_0F\), and similarly for \(x_0w\).

(b) By Euler's formula and (a), \((q+1)\,wH=w(x_0\partial_0H+x_1\partial_1H)=\partial_0F\,\partial_1H-\partial_1F\,\partial_0H\) in \(\mathcal A\). After multiplication by \(y_i\) the right side is a form in \(P^{n-1,n-1}\). Put \(K_j=\partial_i\partial_jF\).
By Lemma~\ref{orth},
\[\Lambda\bigl((q+1)\,w\,y_iH\bigr)=\E[y_i(\partial_0F\,\partial_1H-\partial_1F\,\partial_0H)]=\E[K_0\,\partial_1H-K_1\,\partial_0H];\]
the terms in which both derivatives fall on \(H\) vanish by part (c) of that lemma. On the other hand \(\partial_iDF=D\partial_iF\) is harmonic, so in the same way
\[(q+1)\,\E[\partial_iDF\cdot H]=\sum_j\E[x_j\,\partial_iDF\cdot\partial_jH]=\sum_j\E[\partial^jD\partial_iF\cdot\partial_jH]=(q+1)\,\E[K_0\,\partial_1H-K_1\,\partial_0H],\]
where we used~\eqref{lower} for the harmonic form \(\partial_iF\), which also has degree \(q\) in \(y\). So \(\Lambda((q+1)\,w\,y_iH)=\E[\partial_iDF\cdot H]\).

(c) Let \(A_i=(q+1)\,w\,y_i\) and \(B_i=\partial_iDF\in P^{p-2,q+1}\), so that \(E_i=A_i-B_i\). By (b), \(\Lambda(A_iB_i^*)=\Lambda(B_iB_i^*)\), and the same holds for the complex conjugates. So \(\Lambda(E_iE_i^*)=\Lambda(A_iA_i^*)-\E[B_iB_i^*]\). Since
\(y_i^*=x_i\), we have \(A_iA_i^*=(q+1)^2(x_iw)(x_iw)^*\), and by (a) the sum of these two elements is \((q+1)^2\sum_j\partial_jF(\partial_jF)^*\). By Lemma~\ref{norms}, applied to \(F\) and to \(DF\in\HH^{p-1,q+1}\), the sum in question is
\[(q+1)^2\sum_j\E[\partial_jF(\partial_jF)^*]-\sum_i\E[\partial_iDF(\partial_iDF)^*]=(q+1)^2p\,\E[FF^*]-(p-1)\,\E[DF(DF)^*] ,\]
and \(\E[DF(DF)^*]=p\,(q+1)\,\E[FF^*]\). Here \((q+1)^2p-(p-1)\,p\,(q+1)=p\,(q+1)(q+2-p)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{spin} for \(p-q=2\)]
For \(q=0\) see the end of this section. Let \(q\ge1\), and suppose that \(N\le2l-2\). For \(\eta\in\C^2\) let \(E_\eta=\eta_0E_0+\eta_1E_1\), and let \(B(\eta,\eta)=\Lambda(E_\eta E_\eta^*)\). This is a Hermitian form on \(\C^2\), and its trace is \(0\) by Lemma~\ref{key}(c). By
Lemma~\ref{key}(b), \(\Lambda(aa^*)=\E[gg^*]+B(\eta,\eta)\) for \(a=g+E_\eta\) with \(g\in P^{q,q+1}\). Let \(K_i\subset P^{q,q+1}\oplus\C^2\) be the space of pairs \((g,\eta)\) with \(g+E_\eta\in\mathcal A_i\), for \(i=1,2\). Since
\(\operatorname{codim}\mathcal A_i=(D_0+N)/2\le l(l+1)\) and \(\dim P^{q,q+1}=l(l+1)\), we have \(\dim K_i\ge2\). On \(K_i\) we have \(aa^*=0\), so
\[\E[gg^*]+B(\eta,\eta)=0 .\]
If \(\eta=0\), then \(g=0\). So \(K_i\to\C^2\), \((g,\eta)\mapsto\eta\), is an isomorphism, and \(B(\eta,\eta)\le0\) for all \(\eta\). Since the trace of \(B\) is \(0\), we get \(B=0\). Then \(g=0\) for all elements of \(K_i\), that is,
\(E_\eta\in\mathcal A_1\cap\mathcal A_2=0\) for all \(\eta\).

So \(l\,w\,y_0=\partial_0DF\) in \(\mathcal A\). Multiply by \(x_1\) and by \(x_0\) and use Lemma~\ref{key}(a): the forms \(l\,y_0\partial_0F-x_1\partial_0DF\) and \(l\,y_0\partial_1F+x_0\partial_0DF\) in \(P^{l,l}\) are \(0\) in \(\mathcal A\). Since \(l<p\), they are
\(0\) by property (iv). Multiply the first one by \(x_0\), the second one by \(x_1\) and add: \(l\,y_0\,pF=0\). This contradicts \(F\ne0\).
\end{proof}

If \(q=0\), then \(F\) does not depend on \(y\). It is a polynomial of degree \(p\) in \(x\), its nondegenerate zeros are its simple zeros, and there are exactly \(p\) of them. This completes the proof of Theorem~\ref{spin}. By Lemma~\ref{forms} we obtain the bounds and
the parity in Theorem~\ref{fields}, and the case \(l=1\), where \((p,q)=(2,0)\).

For \(p>q+2\) the trace in Lemma~\ref{key}(c) is negative, and the argument does not apply.

\sect{All values}\label{sec:values}

Let \(p>q\ge1\) and \(r=p-q\). For \(0\le j\le p+q\) let \(F_j\) be the coefficient of \(T^j\) in \((x_1+Tx_0)^p(y_0-Ty_1)^q\), and for \(\rho\in\R\) let
\[c_j(\rho)=\sum_i(-1)^i\binom p{j-i}\binom qi\rho^{\,j-i}\rho^{\,q-i}.\]

\begin{lemma}\label{modes}
\begin{enumerate}
\item[(a)] \(F_j\in\HH^{p,q}\), and \(F_j(z;\bar z)=c_j(\rho)\,e^{\ii(j-q)\varphi}\) for \(z=(\rho e^{\ii\varphi},1)\).
\item[(b)] If \(p=q+2\), there is for each \(j\) a vector spherical harmonic \(V\) of degree \(q+1\) with \(F_j(z;\bar z)=V(x(z))\cdot e(z)\) for \(|z|=1\).
\end{enumerate}
\end{lemma}
\begin{proof}
Let \(\alpha=x_1+Tx_0\) and \(\beta=y_0-Ty_1\). Then \(\Delta\alpha^p\beta^q=pq\,\alpha^{p-1}\beta^{q-1}(T\cdot1+1\cdot(-T))=0\), so all coefficients are harmonic. At the given point \(\alpha=1+T\rho e^{\ii\varphi}\) and \(\beta=\rho e^{-\ii\varphi}-T\), and the
binomial formula gives (a). For (b) note that for an isotropic vector \(\zeta\in\C^3\) the function \((\zeta\cdot x)^{q+1}\) is harmonic, and the form that belongs to it by Lemma~\ref{forms} is \((q+1)\,(\zeta\cdot e(z))\,(\zeta\cdot x(z))^q\). For a suitable
\(\zeta=\zeta(T)\) this is a constant multiple of \(\alpha^2(\alpha\beta)^q=\alpha^p\beta^q\). The forms that come from fields are a vector space, and it contains \(\alpha^p\beta^q\) for all values of \(T\). So it contains the coefficients.
\end{proof}

\begin{lemma}\label{radial}
\begin{enumerate}
\item[(a)] \(c_p(\rho)=\rho^{\,r}G(\rho^2)\) with a polynomial \(G\) of degree \(q\). It has \(q\) different zeros, and all of them are positive.
\item[(b)] Let \(t\) be a zero of \(G\), and \(h_k=c_{p-k}(\sqrt t)\), \(0\le k\le p\). Then \(h_1\ne0\) and \(h_p\ne0\). For \(1\le k<p\) the numbers \(h_k,h_{k+1}\) are not both zero. If \(h_{k+1}=0\), \(1\le k\le p-2\), then \(h_kh_{k+2}<0\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \(G(t)=\sum_i(-1)^i\binom pi\binom qi\,t^{q-i}\). By Leibniz' rule the \(q\)-th derivative of \((1+x)^p(1-x)^q\) is \((-1)^qq!\,(1+x)^{p-q}(1-x)^q\,G\bigl(\frac{1+x}{1-x}\bigr)\). By Rolle's theorem it has \(q\) different zeros in \((-1,1)\).
So \(G\) has \(q\) different positive zeros.

(b) The polynomial \(g=(1+\rho T)^p(\rho-T)^q=\sum_jc_j(\rho)T^j\) satisfies \((1+\rho T)(\rho-T)g'=\bigl(p\rho(\rho-T)-q(1+\rho T)\bigr)g\). Compare the coefficients of \(T^{i+1}\):
\begin{equation}\label{rec}\rho\,(i+2)\,c_{i+2}+\rho\,(p+q-i)\,c_i=\bigl((p-i-1)\rho^2+(i+1-q)\bigr)c_{i+1} .\end{equation}
For \(\rho=\sqrt t\) and \(i=p-k-2\) this is a relation between \(h_k,h_{k+1},h_{k+2}\), in which \(h_k\) and \(h_{k+2}\) have the positive coefficients \(\sqrt t\,(p-k)\) and \(\sqrt t\,(q+k+2)\). We have \(h_0=0\), and \(h_p=c_0(\sqrt t)=t^{q/2}\ne0\). If two
consecutive numbers were zero, then by~\eqref{rec} so would be all later ones, including \(h_p\). So this does not happen, and \(h_1\ne0\). The last claim is~\eqref{rec} with the right side equal to \(0\).
\end{proof}

For \(a=(a_1,\dots,a_p)\in\R^p\) and a zero \(t\) of \(G\) let
\[g_{t,a}=\sum_{k=1}^pa_k\,c_{p-k}(\sqrt t)\,U_{k-1},\]
where \(U_{k-1}\) is the Chebyshev polynomial with \(\sin\varphi\,U_{k-1}(\cos\varphi)=\sin k\varphi\). Call a real polynomial \emph{tame} if it has no multiple zeros in \([-1,1]\). We call \(a\) \emph{regular} if for all zeros \(t\) of \(G\) the polynomial \(g_{t,a}\)
is tame and does not vanish at \(\pm1\). Let \(A(a)\) be the number of zeros of all these polynomials in \((-1,1)\).

\begin{lemma}\label{tame}
Let \((\alpha,\beta)\ne(0,0)\) be real and \(k\ge0\). Then \(\alpha U_k+\beta U_{k+1}\) is tame. If \(\alpha\beta\le0\), then \(\alpha U_k+\beta U_{k+2}\) is tame.
\end{lemma}
\begin{proof}
Let \(m=k+1\) and \(m'=m+1\) or \(m'=m+2\), and let \(g=\alpha U_{m-1}+\beta U_{m'-1}\). A multiple zero \(\cos\varphi\) of \(g\) with \(0<\varphi<\pi\) would be a
common zero of \(f=\alpha\sin m\varphi+\beta\sin m'\varphi\) and \(f'\). Then
\[0=2\,(m'\sin m\varphi\cos m'\varphi-m\cos m\varphi\sin m'\varphi)=(m'-m)\sin(m+m')\varphi-(m+m')\sin(m'-m)\varphi.\]
Recall that \(\lvert\sin N\psi\rvert<N\lvert\sin\psi\rvert\) for integers \(N\ge2\) if \(\sin\psi\ne0\). For \(m'=m+1\) this excludes the equation
at once. For \(m'=m+2\) it leaves only \(\varphi=\pi/2\). But \(f(\pi/2)=(\alpha-\beta)\sin(m\pi/2)\) and
\(f'(\pi/2)=(m\alpha-m'\beta)\cos(m\pi/2)\). Since \(\alpha\beta\le0\), neither bracket is zero, so \(f\) and \(f'\) do not both vanish. At \(1\) we have \(U_{j-1}(1)=j\) and \(U_{j-1}'(1)=\frac13j(j^2-1)\). If \(g(1)=m\alpha+m'\beta=0\), then
\(g'(1)=\frac13m\alpha(m^2-m'^2)\ne0\). The point \(-1\) is similar, since \(U_{j-1}(-c)=(-1)^{j-1}U_{j-1}(c)\).
\end{proof}

\begin{lemma}\label{small}
Let \(a\) be regular and \(a_r\ne0\). For all sufficiently small \(\eps>0\) the form
\[F_p+\eps\sum_{k=1}^pa_kF_{p-k}\in\HH^{p,q}\]
has only nondegenerate zeros, and there are \(2q+r+2A(a)\) of them.
\end{lemma}
\begin{proof}
Let \(z=(w,1)\), \(w=\rho e^{\ii\varphi}\). By Lemmas~\ref{modes} and~\ref{radial} the form is \(e^{\ii r\varphi}(X+\ii\eps Y)\) with
\[X=\rho^rG(\rho^2)+\eps\sum_ka_kc_{p-k}(\rho)\cos k\varphi,\qquad Y=-\sum_ka_kc_{p-k}(\rho)\sin k\varphi .\]
Consider the system \(X=Y=0\) for \(\eps=0\), outside a neighbourhood of \(\rho=0\). Its solutions are the points with \(\rho^2=t\), \(G(t)=0\) and \(\sin\varphi\,g_{t,a}(\cos\varphi)=0\). On each of the \(q\) circles there are two with \(\sin\varphi=0\) and two for each zero of
\(g_{t,a}\) in \((-1,1)\). Since \(G'(t)\ne0\) and \(a\) is regular, the Jacobian determinant is not \(0\) at these points. So for small \(\eps\) there is exactly one zero near each of them, it is nondegenerate, and there are no others in a given annulus
\(\rho_0\le\rho\le\rho_1\). Near \(w=\infty\) there are no zeros, because \(F_p=1\) at \(z=(1,0)\). Near \(w=0\) put \(\eps=\tau^r\) and \(w=\tau\eta\). The form becomes \(\tau^r\bigl(\eta^rG(0)+(-1)^qa_r+O(\tau)\bigr)\), since \(F_{p-k}\) vanishes at
\(w=0\) for \(k\ne r\) and \(F_q=(-1)^q\) there. Here \(G(0)=(-1)^q\binom pq\ne0\). Zeros with \(\rho\le\rho_0\) satisfy \(\lvert\eta\rvert\le\mathrm{const}\), because \(G\) is bounded away from \(0\) there. So for small \(\tau\) there are \(r\) of them, and they are simple. Altogether there are \(\sum_t(2+2A_t)+r\), where \(A_t\) is the number of zeros of \(g_{t,a}\) in \((-1,1)\).
\end{proof}

\begin{lemma}\label{chain}
For every integer \(v\) with \(0\le v\le q(p-1)\) there is a regular \(a\in\R^p\) with \(A(a)=v\) and \(a_r\ne0\).
\end{lemma}
\begin{proof}
Let \(\mathcal T\subset\R^p\) be the set of all \(a\) for which all \(g_{t,a}\) are tame. For \(a\in\mathcal T\) let \(B(a)\) be the number of zeros of all \(g_{t,a}\) in \([-1,1]\). Simple zeros are stable, so \(\mathcal T\) is open and
\begin{equation}\label{semi}A(a)\le A(b)\le B(b)\le B(a)\qquad\text{for }b\text{ close to }a.\end{equation}
In particular, \(A\) is constant near a regular point. Since a regular point can be moved slightly, we need not care about the condition \(a_r\ne0\).

There are \(2q\) linear functionals \(a\mapsto g_{t,a}(1)\) and \(a\mapsto g_{t,a}(-1)\). \emph{No two of them are proportional.} Let \(t,t'\) be zeros of \(G\) and \(\sigma,\sigma'\in\{1,-1\}\), and suppose that
\(g_{t,a}(\sigma)=\gamma\,g_{t',a}(\sigma')\) for all \(a\). Since \(U_{k-1}(\sigma)=\sigma^{k-1}k\), this means \(\sigma^{k-1}h_k=\gamma\,\sigma'^{k-1}h'_k\) for all \(k\), where \(h_k=c_{p-k}(\sqrt t)\), \(h_k'=c_{p-k}(\sqrt{t'})\). Let \(x=\sqrt t\),
\(y=\sqrt{t'}\). By~\eqref{rec} and \(h_0=0\) we have \((q+2)\,h_2/h_1=x+(r-1)/x\), and this is positive. So \(k=1,2\) give \(\sigma=\sigma'\) and \(x+(r-1)/x=y+(r-1)/y\), that is, \(x=y\) or \(xy=r-1\). If \(x\ne y\), then \(q\ge2\) and \(p\ge3\). By~\eqref{rec}
\((q+3)\,h_3/h_2=2x+(r-2)/x-(p-1)h_1/h_2\), so \(k=1,2,3\) give \(2xy=r-2\) in the same way. Together this is \(r=0\), a contradiction.

Suppose now that \(v\) is not a value of \(A\) at a regular point. We claim that \emph{every \(a\in\mathcal T\) has a neighbourhood in which either \(A(b)<v\) for all regular \(b\), or \(A(b)>v\) for all regular \(b\).} If at most one of the \(2q\) functionals vanishes at
\(a\), then \(B(a)\le A(a)+1\), and the claim follows from~\eqref{semi}. In general take a ball around \(a\) in \(\mathcal T\), and two regular points \(b,b'\) in it. Since no two functionals are proportional, we can move \(b'\) slightly so that no two of them vanish at the same point
of the segment from \(b\) to \(b'\). Each point of this segment has a neighbourhood as in the claim. The segment is connected, and regular points are dense in \(\mathcal T\). So the same alternative holds at \(b\) and \(b'\).

Hence \(\mathcal T\) is the union of two open sets, one for each alternative. They are disjoint, because regular points are dense. Let \(e_1,\dots,e_p\) be the standard basis, and consider
\begin{align*}
C_k&=\{\alpha e_k+\beta e_{k+1}:\alpha,\beta>0\},&&1\le k<p,\\
K_k&=\{e_k+\delta((1-\theta)e_{k-1}+\theta e_{k+1}):0\le\theta\le1\},&&2\le k<p.
\end{align*}
On \(C_k\) the polynomials \(g_{t,a}=\alpha h_kU_{k-1}+\beta h_{k+1}U_k\) are tame by Lemmas~\ref{radial}(b) and~\ref{tame}. On \(K_k\) they are tame
if \(\delta>0\) is small. Indeed, if \(h_k\ne0\), then \(g_{t,a}\) is a small perturbation of \(h_kU_{k-1}\), which is tame. If \(h_k=0\), then
\(g_{t,a}=\delta((1-\theta)h_{k-1}U_{k-2}+\theta h_{k+1}U_k)\), and \(h_{k-1}h_{k+1}<0\), so that
Lemma~\ref{tame} applies. The segment \(K_k\) meets \(C_{k-1}\) and \(C_k\). Hence the union of all these sets is a connected subset of \(\mathcal T\),
and one of the two alternatives holds on all of it.

But \(e_1\) is regular, because \(g_{t,e_1}=h_1\) is a nonzero constant, and \(A(e_1)=0\le v\). Also \(e_p\) is regular, \(g_{t,e_p}=h_pU_{p-1}\) has \(p-1\) zeros, all in \((-1,1)\), and \(A(e_p)=q(p-1)\ge v\). Points of \(C_1\) close to \(e_1\) and points of \(C_{p-1}\) close to
\(e_p\) belong to different alternatives. This is a contradiction.
\end{proof}

Lemmas~\ref{small} and~\ref{chain} prove Theorem~\ref{values}(a): the numbers \(2q+r+2v\) with \(0\le v\le q(p-1)\) are all numbers \(N\equiv p+q\pmod2\) from \(p+q\) to \(2pq+p-q\). If \(p=q+1\), this last number is \(p^2+q^2\), and if \(p=q+2\), it is
\(p^2+q^2-2\). So for Theorem~\ref{values}(b) one value is missing.

\begin{lemma}\label{top}
Let \(q\ge1\). There is an \(F\in\HH^{q+2,q}\) with only nondegenerate zeros, \((q+2)^2+q^2\) in number. One can choose it so that \(F(z;\bar z)=V(x(z))\cdot e(z)\), \(|z|=1\), for a vector spherical harmonic \(V\) of degree \(q+1\).
\end{lemma}
\begin{proof}
Let \(p=q+2\), \(r=2\), and take \(F_p+\eps(F_0+\delta F_{q-1})\), that is, \(a=e_p+\delta e_3\) in the notation above. For small \(\delta>0\) this \(a\) is regular, and \(A(a)=q(p-1)\). As in the proof of Lemma~\ref{small} there are \(2q+2q(p-1)=2pq\) zeros near the circles for small \(\eps\). Now
\(a_r=0\). In the coordinate \(w\) near \(0\) the forms \(F_p,F_{q-1},F_0\) are nonzero constants times \(w^2\), \(\bar w\), \(\bar w^q\), up to terms of higher order. For \(w=\eps\eta\) the form is \(\eps^2(c\,\eta^2+c'\,\bar\eta+O(\eps))\) with real constants \(c,c'\ne0\); for \(q=1\) the
last two coincide, and \(c'\) is the sum of their contributions. The equation \(c\,\eta^2+c'\bar\eta=0\) has the solutions \(\eta=0\) and \(\eta^3=-(c'/c)^3\), and they are simple. So there are four more zeros, \(2pq+4=p^2+q^2\) in total. The last claim follows from Lemma~\ref{modes}(b).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{fields} and~\ref{values}(b)]
For Theorem~\ref{values}(b) the bounds and the parity are contained in Theorem~\ref{spin}, and all values occur by part (a) and Lemma~\ref{top}. For Theorem~\ref{fields} let \(l\ge2\), \(q=l-1\), \(p=l+1\), so that \(p+q=2l\) and \(p^2+q^2=2l^2+2\). By Lemma~\ref{forms} the fields
of degree \(l\) give forms in \(\HH^{p,q}\) with the same zeros. Conversely, all forms used in Lemmas~\ref{small} and~\ref{top} come from fields, by Lemma~\ref{modes}(b).
\end{proof}

\sect{The sum of the indices}\label{sec:hemi}

For \(z,c\in\C^2\) and \(F\in P^{p,q}\) the derivative of \(F(z;\bar z)\) at \(z\) in the direction \(c\) is the sum of a linear and an antilinear function of \(c\),
\[\partial_cF=c_0\partial_0F+c_1\partial_1F,\qquad\bar\partial_cF=\bar c_0\partial^0F+\bar c_1\partial^1F,\]
evaluated at \((z;\bar z)\). Let \(z^\perp=(-\bar z_1,\bar z_0)\). We call a zero \(z\) \emph{positive} if \(\lvert\partial_{z^\perp}F\rvert>\lvert\bar\partial_{z^\perp}F\rvert\), and \emph{negative} if the opposite inequality holds. A nondegenerate zero is either positive or
negative, and this sign is its index.

\begin{lemma}\label{index}
Let \(F\in P^{p,q}\), let \(F(z;\bar z)\) not vanish identically, and let all zeros be nondegenerate. Then there are finitely many, and the number of positive zeros minus the number of negative zeros is \(p-q\).
\end{lemma}
\begin{proof}
Choose coordinates such that \((1,0)\) is not a zero. In the coordinate \(w\), \(z=(w,1)\), we have \(F(w,1;\bar w,1)=w^p\bar w^qF(1,w^{-1};1,\bar w^{-1})\). So on a large circle \(F\) has the winding number \(p-q\), and this is the sum of the indices of the zeros inside.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{low}]
For \(q=0\) there are exactly \(p\) zeros. Let \(q=1\), and let \(h\) be the polynomial~\eqref{stars}, of degree \(p+1\). Then \((p+1)F=y_1\partial_0h-y_0\partial_1h\), because both sides are harmonic and give the same polynomial \(h\). So \(z\) is a zero of \(F\) if and only if
\(\partial_{z^\perp}h(z)=0\). Let \(z\), \(|z|=1\), be a point where \(|h|^2/|z|^{2(p+1)}\) has its maximum \(M>0\). For \(|\omega|=1\) and real \(\tau\) put \(c=\omega z^\perp\). Then
\[\lvert h(z+\tau c)\rvert^2\le M(1+\tau^2)^{p+1},\]
with equality for \(\tau=0\). The first derivative at \(\tau=0\) gives \(\re(\overline{h(z)}\,\omega\,\partial_{z^\perp}h(z))=0\) for all \(\omega\), so \(\partial_{z^\perp}h(z)=0\), and \(z\) is a zero of \(F\). The second derivative gives
\(\re(\overline{h(z)}\,\omega^2\,\partial_{z^\perp}^2h(z))\le(p+1)\lvert h(z)\rvert^2\) for all \(\omega\), so \(\lvert\partial_{z^\perp}^2h(z)\rvert\le(p+1)\lvert h(z)\rvert\). But
\[(p+1)\,\partial_{z^\perp}F=-\partial_{z^\perp}^2h(z),\qquad(p+1)\,\bar\partial_{z^\perp}F=z_0\partial_0h+z_1\partial_1h=(p+1)\,h(z).\]
So \(\lvert\partial_{z^\perp}F\rvert\le\lvert\bar\partial_{z^\perp}F\rvert\), and \(z\) is a negative zero. By Lemma~\ref{index} there are at least \(1+(p-1)\) positive zeros. Together these are at least \(p+1\) zeros.
\end{proof}

For Theorem~\ref{hemi} we use a theorem of Laguerre, see~\cite[\S13]{M}.

\begin{lemma}[Laguerre]\label{laguerre}
Let \(P\) be a complex polynomial of degree \(m+1\) with all its roots in the disc \(\lvert\zeta\rvert\le\kappa\), and let \(\lvert y\rvert\kappa<1\). Then \((1+yX)P'-(m+1)yP\) has degree \(m\), and all its roots lie in the same disc.
\end{lemma}
\begin{proof}
Let \(\zeta_1,\dots,\zeta_{m+1}\) be the roots, and let \(\lvert w\rvert>\kappa\). Divided by \(P(w)\), the value at \(w\) is \(\sum_i\frac{1+yw}{w-\zeta_i}-(m+1)y=\sum_i\frac{1+y\zeta_i}{w-\zeta_i}\). The map \(\zeta\mapsto\frac{1+y\zeta}{w-\zeta}\) takes the disc to a disc that does not contain
\(0\), since \(-1/y\) is not in the given disc. So the sum, which is \(m+1\) times a point of a convex set without \(0\), is not \(0\). The coefficient of \(X^{m+1}\) is \(0\), and the coefficient of \(X^m\) is the leading coefficient of \(P\) times \(m+1+y\sum_i\zeta_i\ne0\).
\end{proof}

\begin{lemma}\label{discs}
Let \(F\in\HH^{p,q}\), and let \(h\) be the polynomial~\eqref{stars}. Suppose that \(h(1,0)\ne0\) and that all zeros of \(h(w,1)\) lie in the disc \(\lvert w\rvert\le\kappa\). Then \(F(w,1;y,1)\ne0\) if \(\lvert w\rvert>\kappa\) and \(\lvert y\rvert\kappa<1\).
\end{lemma}
\begin{proof}
We show by induction on \(q\) that for fixed \(y\) the polynomial \(F(X,1;y,1)\) has degree \(p\) and all its roots in the disc. For \(q=0\) it is \(h(X,1)\). Let \(q\ge1\), and let \(D^+=x_0\partial^1-x_1\partial^0\). Then \(D^+F\in\HH^{p+1,q-1}\), and by Euler's formula it gives the polynomial
\(q\,h\). A computation with \(\Delta F=0\) shows \(DD^+F=(p+1)\,q\,F\). So with \(P=(D^+F)(X,1;y,1)\)
\[(p+1)\,q\,F(X,1;y,1)=(\partial_0-y\,\partial_1)D^+F=(1+yX)P'-(p+1)\,y\,P,\]
where we used \(X\partial_0+\partial_1=p+1\) on \(D^+F\). By induction \(P\) has degree \(p+1\) and all its roots in the disc. Apply Lemma~\ref{laguerre}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hemi}]
Choose coordinates in \(\C^2\) such that the centre of the hemisphere is \(w=0\), \(z=(w,1)\). Then \(h(1,0)\ne0\), and all zeros of \(h(w,1)\) satisfy \(\lvert w\rvert\le\kappa\) for some \(\kappa<1\). Consider on the circle \(\lvert w\rvert=1\) the functions
\[f_\theta(w)=F(w,1;\theta\bar w,1),\qquad0\le\theta\le1 .\]
By Lemma~\ref{discs} they have no zeros there, so their winding numbers are equal. The function \(f_0\) is the polynomial \(F(X,1;0,1)\) of degree \(p\) with all its roots inside the circle. So \(f_1(w)=F(w,1;\bar w,1)\) has the winding number \(p\), and there are at least
\(p\) positive zeros. By Lemma~\ref{index} the number of negative zeros is at least \(p-(p-q)=q\).
\end{proof}

\paragraph{A remark (not formalized).}
The group \(SL_2(\C)\) acts on \(h\), but the zeros of \(F\) depend also on the Hermitian metric of \(\C^2\), that is, on a point of hyperbolic space \(\mathbb H^3\). The Majorana points lie in an open hemisphere if and only if this point is not in the convex hull of the zeros of \(h\), which are points at infinity of
\(\mathbb H^3\). So for given \(h\) the conjecture is open only for the metrics in a convex ideal polyhedron.

\sect{Larger spin weights (not formalized)}\label{sec:larger}

The results of this section are not used elsewhere, and they have been proved only in this text.

\begin{prop}\label{extreme}
Let \(q\ge1\) and \(q<p\le2q+1\), that is, \(0<s\le(l+1)/3\). Every \(N\equiv p+q\pmod2\) with \(p+q\le N\le p^2+q^2\) is the number of zeros of some \(F\in\HH^{p,q}\) with only nondegenerate zeros.
\end{prop}
\begin{proof}
\emph{The maximum.} We use the forms of Section~\ref{sec:values} with the roles of \(z_0=0\) and \(z_1=0\) as before. Let \(F=F_p+cF_0\) with a small \(c>0\). For \(|z|=1\), \(z_0z_1\ne0\), and up to constants,
\[F=z_0^r\bigl(g(t)+c\,\psi(t)e^{\ii p\varphi}\bigr),\qquad t=|z_1|^2,\quad\psi(t)=t^{p/2}(1-t)^{(2q-p)/2},\quad \varphi=\arg z_1-\arg z_0,\]
where \(g\) is a polynomial with \(q\) simple zeros in \((0,1)\) and \(g(0),g(1)\ne0\). So the zeros lie on the circles where \(|g|=c\psi\), and on each of them there are \(p\). If \(c\) is small, there are two such circles near each of the \(q\) zeros of \(g\). If \(p\le2q\), there
are no others. If \(p=2q+1\), then \(\psi(t)\to\infty\) for \(t\to1\), and there is one more circle near \(t=1\). In all cases \((g/\psi)'\neq0\) on these circles, and the zeros are nondegenerate. The point \(z_1=0\) is not a zero. Near \(z_0=0\), in the coordinate \(w=z_0/z_1\), \(F\) is a constant
times \(w^r+c'\bar w^q\), up to smaller terms, where \(r\le q\) and \(c'\) is small, if \(p\le2q\). If \(p=2q+1\), then \(r=q+1\), and the main term is a constant times \(\bar w^q\). Let \(k=r\) in the first case and \(k=q\) in the second. There are harmonic polynomials
\(w^k+\sum_{j<k}(\alpha_jw^j+\beta_j\bar w^j)\) with \(k^2\) nondegenerate zeros~\cite{W}. Such a polynomial, or its complex conjugate, describes \(F+\sum_{|j|<k}\varepsilon^{k-|j|}\gamma_jF_{q+j}\) in the coordinate \(w/\varepsilon\) for \(\varepsilon\to0\) and suitable constants
\(\gamma_j\). So for small \(\varepsilon\) this form has \(k^2\) nondegenerate zeros near \(z_0=0\), and the zeros on the circles persist. The total number is \(2q\cdot p+(p-q)^2=p^2+q^2\) in the first case, and \((2q+1)p+q^2=p^2+q^2\) in the second.

\emph{The values in between.} Let \(f_0,f_1\in\HH^{p,q}\) have only nondegenerate zeros, \(N_0\) and \(N_1\) in number. We show that every integer between \(N_0\) and \(N_1\) of the same parity occurs. Let \(|z|=1\), and use the forms \(F_j\) for the basis \(z,z^\perp\) instead of the standard one.
The coefficients of \(f\) in this basis are coordinates on \(\HH^{p,q}\). Write \(j=q+i\), \(-q\le i\le p\). In the coordinate \(w\) with \(wz+z^\perp\) the form with the number \(i\) starts with a constant times \(w^i\), \(i\ge0\), or \(\bar w^{-i}\), \(i\le0\). So the value of \(f\) at \(z^\perp\) is the
coordinate \(c_0\), the first derivative is given by \(c_1,c_{-1}\), and if \(c_0=0\), the second derivative is given by \(c_2,c_{-2}\), as far as these are present; \(c_2\) is present because \(p\ge2\). Hence the condition that a given point is a degenerate zero, \(c_0=0\) and
\(|\alpha c_1|=|\beta c_{-1}|\) with constants \(\alpha,\beta\ne0\), has real codimension \(3\). The degenerate zero is a \emph{fold} if the first derivative has rank one, and the second derivative in the direction of its kernel is not in its image. If it is not a fold, then \(c_1=c_{-1}=0\), or
\(c_2,c_{-2}\) satisfy one more nontrivial real linear equation. So the pairs (form, point) with a degenerate zero that is not a fold have codimension at least \(4\). By Thom's transversality theorem a generic path from \(f_0\) to \(f_1\) contains only finitely many forms with degenerate zeros, all
these zeros are folds, and the path passes each of them transversally. So two zeros appear or disappear there.

It remains to exclude two folds at different points \(z,z'\) at the same time. The forms with a fold near \(z\) form a smooth hypersurface in \(\HH^{p,q}\) whose tangent space is the kernel of \(\delta\mapsto\re(\kappa\,\delta(z))\) for some \(\kappa\neq0\). If the hypersurfaces at \(z\) and \(z'\) had
the same tangent space, then \(\delta(z)\) and \(\delta(z')\) would be proportional for all \(\delta\in\HH^{p,q}\). Let \(\ell\) be a linear form with \(\ell(z)=0\). Then \(\ell(x)^p\,\ell(y_1,-y_0)^q\) is harmonic and vanishes only at \(z\) and \(z^\perp\). So \(z'\) is the point \(z^\perp\). But the
form that corresponds to \(i=0\) vanishes at one of these two points and not at the other one, because \(r\ne0\). So the hypersurfaces are transversal, and a generic path does not meet their intersection. Hence the number of zeros changes by \(\pm2\) at finitely many moments and is constant otherwise.
\end{proof}

\paragraph{Degenerate zeros.}
The proof of Theorem~\ref{hemi} also shows the following. If \(F\in\HH^{p,q}\), \(F\ne0\), has finitely many zeros, and the Majorana points lie in an open hemisphere, then the sum of \(\lvert\operatorname{ind}\rvert\) over the zeros is at least \(p+q\). Indeed, the indices inside the
circle have sum \(p\), and the others have sum \(-q\).

\sect{What was checked}\label{sec:checks}

\paragraph{Lean.}
The proofs in the folder \code{formal} of the \href{https://github.com/arturfse/math/tree/main/07-vector-harmonics}{project repository} use Lean~4.37.1 and Mathlib. The theorems, propositions, corollaries and lemmas of Sections~\ref{sec:intro}--\ref{sec:hemi} have complete
proofs there, without additional axioms. Comparator compared these 29 statements with a separate specification that imports only Mathlib. Six checkers accepted them, and five deliberately altered specifications were rejected. The comparison ran on macOS without a sandbox. The names in the following table belong to the namespace \code{VectorHarmonics.Main}.

\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
statement&Lean&statement&Lean\\\midrule
Theorem~\ref{fields}&\code{field\_classification},&Lemma~\ref{halves}&\code{halves}\\
&\code{field\_degree\_one}&Lemma~\ref{key}&\code{section\_w}, \code{extra}\\
Theorem~\ref{spin}&\code{spin\_bounds}&Lemma~\ref{modes}&\code{modes}, \code{modes\_fields}\\
Theorem~\ref{values}&\code{spin\_values},&Lemma~\ref{radial}&\code{radial}\\
&\code{spin\_classification}&Lemma~\ref{tame}&\code{tame\_pairs}\\
Theorem~\ref{hemi}&\code{hemisphere}&Lemma~\ref{small}&\code{small\_perturbation}\\
Proposition~\ref{low}&\code{low\_degree}&Lemma~\ref{chain}&\code{all\_counts}\\
Corollary~\ref{pol}&\code{circular\_polarization}&Lemma~\ref{top}&\code{top\_value}\\
Lemma~\ref{orth}&\code{gauss\_rules}, \code{orthogonality}&Lemma~\ref{index}&\code{index\_formula}\\
Lemma~\ref{norms}&\code{lowering}&Lemma~\ref{laguerre}&\code{laguerre}\\
Lemma~\ref{forms}&\code{hopf}, \code{field\_form}&Lemma~\ref{discs}&\code{two\_discs}\\
Lemma~\ref{coprime}&\code{coprime}&&\\
Lemma~\ref{noether}&\code{exists\_frame}, \code{functional}&&\\\bottomrule
\end{tabular}
\end{center}

\noindent The formal proofs follow the text with some changes. Lemma~\ref{noether} is proved with resultants instead of sheaf cohomology. In Lemma~\ref{halves} the splitting into local algebras is replaced by an element \(t\) with \(t^2=-1\) on the common kernel of the real characters. Mathlib does not
contain the degree of a map, so winding numbers are defined by an integral over an annulus, and Lemma~\ref{index} and the homotopy invariance are proved from there.

Not formalized are Section~\ref{sec:larger} with Proposition~\ref{extreme}, the remark at the end of Section~\ref{sec:hemi} and the results quoted from the literature. Conjecture~\ref{conj} is open.

\paragraph{Computations.}
For \(l=2,3,4\) and every even \(N\) from \(2l\) to \(2l^2+2\), the file \code{examples.json} in the repository contains an explicit field of degree \(l\) with integer coefficients and \(N\) nondegenerate zeros. A program verifies them in exact
rational arithmetic; they are not part of the Lean proofs. For \(p=q+2\le7\) the identities in Lemma~\ref{key} were checked in the same way on all basis vectors.

For Conjecture~\ref{conj} we searched for counterexamples with \((p,q)=(5,2)\), \((6,2)\), \((6,3)\), \((7,3)\), which are among the first cases without a proof. We also considered the limit \(p\to\infty\) for \(q=2,3\),
where \(f\) becomes an eigenfunction of a higher Landau level on the plane. In about \(6\cdot10^5\) evaluations, part of them in a directed search that moves zeros of opposite index towards each other, no form with fewer
than \(p+q\) zeros was found.

\paragraph{Methodology and contact.}
AI assistants developed the proofs, wrote the Lean code, the programs and this text, and ran the checks. The project coordinator chose the direction of
the work and has not verified the proofs. There has been no independent human review. Please report corrections on
\href{https://github.com/arturfse/math/issues}{GitHub}.

\smallskip
\noindent\emph{Project coordination and correspondence:} Artur Arslanov
(\href{https://github.com/arturfse}{\texttt{github.com/arturfse}})

\end{document}